\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm,top=27mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{amsmath,amssymb,booktabs,array,tabularx,fancyhdr,xcolor,needspace}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{hyperref}
\definecolor{ink}{HTML}{163850}
\definecolor{link}{HTML}{125C77}
\hypersetup{pdftitle={Fixed parameters for definedness tests in Kneser tetration},
 pdfauthor={Etsuo Kato},colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link}
\newcounter{result}[section]
\renewcommand{\theresult}{\thesection.\arabic{result}}
\newcommand{\result}[3]{\par\addvspace{9pt}\Needspace{3\baselineskip}%
 \refstepcounter{result}\label{res:#2}\noindent
 {\color{ink}\bfseries #1 \theresult#3.}\enspace\ignorespaces}
\newcommand{\proofstart}[1]{\par\addvspace{5pt}\Needspace{2\baselineskip}\noindent\textit{#1.}\enspace\ignorespaces}
\newcommand{\proofend}{\unskip\nobreak\hfill\penalty50\hskip1em\null\nobreak\hfill$\square$\par}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Fixed parameters for definedness tests\\[3pt] in Kneser tetration\par}
\vspace{10pt}
{\large Etsuo Kato\par}
\vspace{3pt}
4 January 2027
\end{center}
\begin{abstract}

A definedness test for positive-height Kneser tetration fixes one argument at each step and separates two inputs if it succeeds on exactly one. We prove that two fixed rational parameters suffice and one real parameter never does. Write $T_w$ for normalized tetration of base $w>\eta=e^{1/e}$ and $A_w$ for its inverse. Fix $c>\eta$. For $s>0$, chains of base-$c$ steps followed by height-$s$ steps separate all pairs exactly when $0<s<1$ and $T_c$ has no positive fixed point. This includes every $c\ge2$ and $0<s<1$. If $T_c$ has $m\ge1$ positive fixed points, each class of inputs indistinguishable by arbitrary chains over $\{c,s\}$ has at most $m$ elements for $0<s<1$. We give a sufficient condition for separation using first exits of the fixed points. The proof uses $1-A_w(\eta)\asymp w-\eta$ as $w\downarrow\eta$ and the large-base limit
\[
\frac{\log\log\log T_w(s)}{\log\log\log w}\longrightarrow s
\]
locally uniformly for $0<s<1$. The same coordinate estimates determine the order of the height derivative at height one.

\end{abstract}
\noindent{\small \textbf{Keywords.} Kneser tetration, Abel equation, conformal mapping, partial operations, separation by definedness.\par}

\noindent{\small \textbf{2020 Mathematics Subject Classification.} 39B12, 30C20, 08A55.\par}

\section{The change of quantifiers}\label{sec:1}

Write $\eta=e^{1/e}$, $\mathcal B=(\eta,\infty)$, $X=(0,\infty)$. For an admissible base $b>\eta$, let $T_b:(-2,\infty)\to\mathbb R$ be normalized Kneser tetration and $A_b:\mathbb R\to(-2,\infty)$ its inverse. We use Kneser's construction \cite{Kneser} in the form given in \cite{KatoAbel}. In related work, Seo \cite[Theorem~A]{SeoConvex} proves existence and uniqueness for the normalized functional equation on $(-2,\infty)$ under exponential convexity of the height derivative. We do not assume this convexity.

In our normalization $A_b(0)=-1$, and the holomorphic extension needed below is specified in Section~\ref{sec:3}. All logarithms are natural unless a base is indicated. We write $f^{\circ n}$ for iteration. We use the real identities
\[
T_b(0)=1,\qquad T_b(1)=b,\qquad T_b(t+1)=b^{T_b(t)}
\]
and strict increase in height. The partial operation has domain $\mathcal B\times X$. For $P\subset X$, allowed steps are
\[
L_b(x)=T_b(x)\quad(b\in P\cap\mathcal B),\qquad
F_s(w)=T_w(s)\quad(s\in P,\ w\in\mathcal B).
\]
A chain is undefined if any step fails. It separates two inputs if it is defined at exactly one. A separating set $P$ must work for every distinct pair, allowing the chain to vary. Each parameter can be used repeatedly in either position when admissible.

The optimal uniform depth in \cite[Theorem~4.3]{KatoCongruences} is three for this family when parameters can depend on the pair. A fixed finite set at bounded depth gives only finitely many chains and hence finitely many definedness patterns. For restricted ordinary exponentiation two fixed rational values suffice at varying depth \cite[Proposition~5.2]{KatoCongruences}. Its construction combines powers by multiplying their exponents. For tetration we amplify the gap by iterating a single fixed-base map. We then descend at a single fractional height until the base condition fails for one input.

\result{Proposition}{1.1}{} Any separating set contains a number greater than $\eta$ and a number less than 1. In particular no singleton suffices.

\proofstart{Proof} Without an admissible base every nonempty chain fails on $(0,\eta]$. If all parameters are at least 1, every allowed step carries $\mathcal B$ into $\mathcal B$, since $T_b(w)>b$ for $w>1$ and $T_w(s)\ge w$ for $s\ge1$. \proofend

\result{Theorem}{1.2}{} Let $c>\eta$ satisfy $T_c(t)>t$ for all $t>0$. This holds in particular for every real $c\ge2$. For $s>0$, the set $\{c,s\}$ separates every distinct pair if and only if $0<s<1$. In the affirmative case every pair can be separated by a chain
\[
F_s^{\circ k}\circ L_c^{\circ n},\qquad k,n\ge1.
\]
The minimum cardinality is two both for real parameters and for rational parameters.

Section~\ref{sec:5} shows that the hypothesis on $c$ is necessary for chains in this order. General chains can also use $c$ as a height. Proposition~\ref{res:5.4} bounds the size of an indistinguishability class by the number of positive fixed points when these exist. Proposition~\ref{res:5.5} gives a sufficient condition for complete separation in terms of the first exits of those points under $F_c$.

Theorem~\ref{res:1.2} answers the finite-parameter question of \cite[Section~6]{KatoCongruences}.

Paulsen \cite{Paulsen} studies tetration as a function of the base at fixed fractional heights, including analytic continuation in the base at height $1/2$. Our separation argument uses quantitative estimates at both ends of the real base interval. Near $\eta$ we force the smaller orbit to leave the domain in finitely many steps. At infinity we bound the number of steps needed to reach a bounded interval while keeping the other orbit large.

\section{Descent and a comparison criterion}\label{sec:2}

We first control the dependence of $A_w(x)$ on its argument $x$ uniformly as the base approaches $\eta$ from above.

\result{Lemma}{2.1}{ (critical-base estimate)} As $w\downarrow\eta$,
\[
A_w'(x)\asymp 1\quad(\eta\le x\le w),\qquad 1-A_w(\eta)\asymp w-\eta.
\]
Consequently, for every $0<s<1$ and $M>\eta$ there is an integer $N$ such that $F_s^{\circ N}$ is undefined on all of $(1,M]$. Every fixed iterate is defined on a tail and tends to infinity there.

\proofstart{Proof} Set $f(z)=w^z$, $\lambda=\log w$, and let the principal upper fixed point be $a_w+i b_w$ with modulus $q$ and argument $\theta$. By \cite[(1.1)]{KatoAbel},
\[
q=e^{\theta\cot\theta},\quad a_w=q\cos\theta,\quad b_w=q\sin\theta,\quad
\lambda q=\theta/\sin\theta,\quad f(a_w)=q.
\]
As $w\downarrow\eta$, $\theta\to0$, $a_w,q\to e$ and $\Delta=q-a_w\sim e\theta^2/2=o(b_w)$. We take $w$ close enough to $\eta$ that $w<a_w$. By \cite[Sections~3 and 7.2]{KatoAbel}, $A_w$ is univalent on $\{\Re z>a_w,\ |z|<q\}$, extends through the open edges and has increment one from chord to arc. Its exponential $e^{2\pi i A_w}$ identifies precisely the glued pairs in the initial region with its open edges, by the uniformization of \cite[Section~3.2]{KatoAbel}. The real normalization only multiplies this exponential by a constant.

\emph{Across the chord.} Put $\Omega_w=\{z:\Re z>a_w,\ |z|<q\}$ and \mbox{$\mathbb D(z_0,r_0)=\{z:|z-z_0|<r_0\}$}. On $\mathbb D(a_w,\Delta/4)$ use the chart
\[
\widehat A(z)=
\begin{cases}
A_w(z),&\Re z\ge a_w,\\
A_w(f(z))-1,&\Re z<a_w.
\end{cases}
\]
The right half lies in $\Omega_w$ since $|z|<a_w+\Delta/4<q$. On the entire disk $|f'|\le\lambda q e^{\lambda\Delta/4}<2$ for $w$ close enough to $\eta$. Hence on the left half
\[
|f(z)|<q,\qquad |f(z)-q|\le 2|z-a_w|<\Delta/2.
\]
In particular $\Re f(z)>a_w+\Delta/2$, whereas the right half has real part below $a_w+\Delta/4$. The two images lie in disjoint parts of $\Omega_w$, where the quotient has no identifications. The map $f$ is injective on the disk since its diameter is less than the imaginary period $2\pi/\lambda$. The vertical diameter lies on the open chord since $\Delta/4<b_w$, and its distinct points represent distinct seam points. The two formulas agree as germs there by the increment identity and the identity theorem. This proves that the disk embeds in the quotient. Therefore $e^{2\pi i\widehat A}$ is injective, and so is $\widehat A$. On the real line the chart agrees with $A_w$ by the Abel equation.

\emph{Disks of a common radius.} For every $x\in[a_w,q]$ we now construct a holomorphic extension $\mathcal A_x$ of the real germ of $A_w$ to $\mathbb D(x,\rho_0)$, $\rho_0=\Delta/32$, such that $e^{2\pi i \mathcal A_x}$ is injective.

\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item If $a_w\le x\le a_w+\Delta/8$, the disk lies in $\mathbb D(a_w,\Delta/4)$, so take $\widehat A$.
\item If $a_w+\Delta/8\le x\le q-\Delta/16$, the disk lies in $\Omega_w$, so take $A_w$.
\item If $q-\Delta/16\le x\le q$, the disk lies in $\mathbb D(q,3\Delta/32)$. Here $g(z)=\operatorname{Log}(z)/\lambda$ is a single-valued injective inverse branch with $g(q)=a_w$ and $|g'|\le1/(\lambda(q-3\Delta/32))<2$ for the bases considered. Its image lies in $\mathbb D(a_w,3\Delta/16)$. Take $\mathcal A_x=1+\widehat A\circ g$. The real Abel equation ensures agreement with the real germ.
\end{enumerate}

\emph{Two-sided derivative estimate.} Each $\mathcal A_x$ is univalent. The value $\mathcal A_x(x)+1$ is omitted on its disk, since attaining it would repeat the exponential value at the center. By the Koebe quarter theorem \cite[Chapter~2]{Duren}, \cite[Theorem~3.3]{Hotta}, the image contains the open disk about $\mathcal A_x(x)$ of radius $\rho_0 A_w'(x)/4$. Thus
\[
A_w'(x)\le 4/\rho_0=128/\Delta .
\]
For the reverse bound, the unit increment gives a point $x_*\in(a_w,q)$ with $A_w'(x_*)=1/\Delta$. Apply the distortion theorem \cite[Theorem~3.4]{Hotta} to
\[
\zeta\longmapsto \frac{\mathcal A_x(x+\rho_0\zeta)-\mathcal A_x(x)}{\rho_0 A_w'(x)}.
\]
For real $y\in[a_w,q]$ with $|y-x|\le \rho_0/2$, the derivative ratio $A_w'(y)/A_w'(x)$ is at least \mbox{$(1-1/2)/(1+1/2)^3=4/27$}. Indeed $\mathcal A_x$ and $A_w$ agree near the center on the real line and hence on the whole real diameter by real analyticity. Thus the derivative at the next center is the same regardless of the chart used. Joining $x_*$ to any point of $[a_w,q]$ takes at most $64$ such steps. We obtain
\[
(4/27)^{64}/\Delta\le A_w'(x)\le128/\Delta\qquad(a_w\le x\le q).
\]

\emph{Transport along the real orbit.} For $x\in[\eta,w]$ put $x_0=x$, $x_{j+1}=f(x_j)$ and $\delta_j=x_{j+1}-x_j$. These increments are positive since $\log t/t\le1/e<\lambda$ for $t>0$. The orbit has no finite limit, so the first $n$ with $x_n\ge a_w$ exists and $x_n< f(a_w)=q$. By convexity the secant slope lies between the endpoint derivatives, whose ratio is explicit.
\[
f'(x_j)\le\frac{\delta_{j+1}}{\delta_j}\le f'(x_{j+1})
=e^{\lambda\delta_j} f'(x_j).
\]
Multiplication for $0\le j<n$ yields
\[
e^{-\lambda(x_n-x)}\frac{\delta_n}{\delta_0}
\le(f^{\circ n})'(x)\le\frac{\delta_n}{\delta_0}.
\]
The exponent involves only $\sum_{j=0}^{n-1}\delta_j=x_n-x$. The exponential factor is bounded away from zero since $x_n<q\to e$, and $\delta_0\to\eta^\eta-\eta>0$ uniformly on the shrinking interval. On $[a_w,q]$, $f'(t)=\lambda f(t)\to1$ uniformly. In particular $1/2\le f'\le2$ there. Using $f(a_w)=q$ gives
\[
\delta_n=\Delta+\int_{a_w}^{x_n}(f'(t)-1)\,dt\in[\Delta/2,2\Delta].
\]
Thus $(f^{\circ n})'(x)\asymp\Delta$ with constants independent of the hitting time. At the chosen $x$ hold $n$ fixed and differentiate the identity $A_w(f^{\circ n}(t))=A_w(t)+n$, valid for every real $t$. We obtain
\[
A_w'(x)=A_w'(x_n)(f^{\circ n})'(x)\asymp1.
\]
Integration from $\eta$ to $w$, using $A_w(w)=1$, proves the stated order. This one-sided estimate neither requires nor establishes analyticity in the base at $\eta$.

\emph{Failure on bounded intervals.} For fixed $0<s<1$, choose $0<\epsilon<M-\eta$ such that $A_w(\eta)>s$ for $\eta<w\le\eta+\epsilon$. There $F_s(w)<\eta$, so the next application fails. On $[\eta+\epsilon,M]$, the continuous positive difference $w-F_s(w)$ has a positive minimum by \cite[Theorem~D]{KatoAbel} and strict height monotonicity. Thus a uniformly bounded number of steps takes every input below $\eta+\epsilon$ or fails earlier. Inputs at or below $\eta$ fail immediately. Finally $F_s(w)\to\infty$ since \cite[Theorem~E, (1.7)--(1.8)]{KatoAbel} gives $A_w(z)=O(1/(\lambda q))\to0$ for each fixed $z>1$ as $w\to\infty$, with $q$ now the fixed-point modulus at that large base. Finite composition gives the assertion for fixed iterates. \proofend

\result{Theorem}{2.2}{ (comparison criterion)} Fix $c>\eta$ and $0<s<1$, and write $L=L_c$. Suppose there are a continuous strictly increasing unbounded function $H$ on a right ray, an integer $\ell\ge1$, and $0<a\le b_0<\infty$ such that for all sufficiently large $w$ the entire block $F_s^{\circ\ell}(w)$ is defined, its output belongs to the domain of $H$, and
\begin{equation}\label{eq:1}
a\le H(w)-H(F_s^{\circ\ell}(w))\le b_0.
\end{equation}
Fix a pair $0<u<v$ and put $u_n=L^{\circ n}(u)$ and $v_n=L^{\circ n}(v)$. Suppose $u_n,v_n\to\infty$ and
\begin{equation}\label{eq:2}
\limsup_{n\to\infty}\frac{H(L(v_n))}{H(L(u_n))}=\infty.
\end{equation}
Then some chain $F_s^{\circ k}\circ L^{\circ n}$ with $k,n\ge1$ separates $u$ and $v$.

\proofstart{Proof} Choose $M>\eta$ so that \eqref{eq:1} holds with the entire block defined for $w>M$ and $H(M)>0$.

Start at $U_n=L(u_n)$ and $V_n=L(v_n)$ for large $n$. Apply blocks of $\ell$ descent steps until the smaller starting input's trajectory first ends a block at or below $M$. The block count satisfies
\[
J\le 1+(H(U_n)-H(M))/a,
\]
since each completed block before the last lowers the coordinate by at least $a$. Indefinite continuation above $M$ is impossible. Along a subsequence from \eqref{eq:2}, $H(V_n)-b_0J$ tends to infinity. For those $n$ with this lower bound above $H(M)$, induction proves that all $J$ blocks exist on the other trajectory and it ends arbitrarily high. This argument does not require $F_s$ to be increasing in the base.

The first trajectory is now in $(1,M]$. Append $F_s^{\circ N}$ from Lemma~\ref{res:2.1}. This fails on the first trajectory and succeeds on the second for sufficiently large indices of the subsequence. All step counts are chosen from the pair in advance. If $J$ blocks were used, the chain is $F_s^{\circ(\ell J+N)}\circ L^{\circ(n+1)}$, with no branching. \proofend

\section{A uniform estimate on the real interval}\label{sec:3}

Throughout Section~\ref{sec:3} we take $w$ sufficiently large. Write $\lambda=\log w$ and let $Qp$ be the principal upper fixed point of $z\mapsto w^z$, with $Q>0$, $p=e^{i\theta}$ and $0<\theta<\pi$. Put
\[
R=\lambda Q=\theta/\sin\theta,\qquad c_{\theta}=-\cos\theta,\qquad r=\log R.
\]
The fixed point equation gives $Q=e^{-c_{\theta}R}$ and $\log\lambda=r+c_{\theta}R$. Thus $\theta\to\pi$, $c_{\theta}\to1$, $R\sim\log\lambda$, and $p=-c_{\theta}+i\theta/R$. Define
\[
U(z)=A_w(Qz)+1,\qquad B_w=U'(0).
\]

\result{Theorem}{3.1}{} Uniformly for $0\le y\le1$,
\begin{equation}\label{eq:3}
U(-c_{\theta}+R^{-y})=-y+O((\log r)/r),\qquad B_w\asymp 1/r.
\end{equation}

We first control the imaginary part of a difference of two coordinates by the maximum principle. The real part then follows inside a disk by integration. To transfer that estimate to the real axis we follow circles in a linearizing coordinate through a bounded number of glued edges. All constants below are independent of sufficiently large $R$.

\subsection{The two coordinates}\label{sec:3.1}

We specify the input from \cite[Sections~2--3, the symmetry argument at the end of Section~3, and Section~8.4]{KatoAbel}. In the scaled initial region
\[
\Omega=\{z:\Re z>-c_{\theta},\ |z|<1\},\qquad F(z)=e^{R(z+c_{\theta})},
\]
$U$ is univalent, real and increasing on the real interval in that region, and extends across the open sides with $U(F(z))=U(z)+1$ on the chord. The upper chord $-c_{\theta}+i\alpha/R$ is identified with $e^{i\alpha}$ for $0<\alpha<\theta$. The upper half with these sides identified and the end $p$ filled in is a disk $S$ with real boundary (the endpoints $-c_{\theta},1$ are identified). The function $e^{2\pi iU}$ maps $S$ conformally onto the unit disk, taking the end to zero. In particular $h=\Im U$ is positive off the end in $S$ and vanishes on the real boundary.

Let $g(z)=-c_{\theta}+(\operatorname{Log}z)/R$ on the upper half-plane, using the principal logarithm. The normalized linearizer $K$ there has $K(p)=0$, $K'(p)=1$ and $K(g(z))=K(z)/(Rp)$. Write
\[
K(z)=(z-p)e^{J(z)},\quad J(p)=0,\qquad
V(z)=\frac{\operatorname{Log}(z-p)+J(z)}{\mu},\quad \mu=r+i\theta .
\]
The logarithm of $z-p$ on the initial region uses arguments in $[-\pi/2,\pi/2]$. By \cite[Lemma~2.1 and (3.1)]{KatoAbel}, $V$ has increment one across the seam and $t=e^{2\pi iV}$ is an injective holomorphic coordinate on $S$ with a simple zero at the end. In the notation of \cite[(2.1)]{KatoAbel} we have $K(z)=\chi(Qz)/Q$, so the logarithmic coordinate differs from the original one by $-(\log Q)/\mu$. This only rescales its exponential by a nonzero constant. Hence $\psi=U-V$ is single-valued on $S$ and extends holomorphically across the end, since the two exponentials have simple zeros there. Indeed their quotient has a local holomorphic logarithm at the end, differing from $2\pi i\psi$ by a constant multiple of $2\pi i$ on a punctured neighborhood. Write $\nu=\Im V$ and denote the value of the extended difference at the filled end by $\psi(p)$.

\result{Lemma}{3.2}{} For any fixed $0<\epsilon<1/4$, on the closed upper initial region outside $|z|<\epsilon$, excluding $p$,
\begin{equation}\label{eq:4}
\nu(z)=\frac{-\theta\log|z-p|}{r^2+\theta^2}+O_\epsilon(1/r).
\end{equation}
The formula uses upper limits at real points. In a fixed neighborhood of $p$ we have $K(p+u)=u+O(u^2)$ and $K'(p+u)=1+O(|u|)$ uniformly.

\proofstart{Proof} On $|u|<1/2$ use the local branch $g(p+u)=p+R^{-1}\log(1+u/p)$. It contracts distances to $p$ by at most $2/R$. Put
\[
E(z)=p\,\frac{\operatorname{Log}z-i\theta}{z-p}.
\]
Locally $E(p+u)=1+O(|u|)$, and $J(z)=\log E(z)+J(g(z))$ with the logarithm zero at $p$. Summing along the contracting orbit on a smaller fixed disk gives a holomorphic extension with $J(p+u)=O(|u|)$. The derivative bound follows by Cauchy's estimate. On the indicated outer set $g(z)-p=O_\epsilon(1/R)$. The quotient $(\operatorname{Log}z-i\theta)/(z-p)$ has negative imaginary part in the upper half-plane by the integral of $1/\zeta$ along the segment from $p$ to $z$. Thus its argument plus $\theta$ gives a bounded lift for $\arg E$. Its modulus is bounded above and away from zero by compactness, using the removable value near $p$ and the upper logarithm at negative real points (also in the limit $p=-1$). The same identity now gives $J=O_\epsilon(1)$, proving \eqref{eq:4}. \proofend

\subsection{A maximum principle estimate}

Let $S_\epsilon$ be the compact surface obtained from the closed upper quotient disk by deleting the portion $|z|<\epsilon$ at the real boundary. The cut misses both glued sides for sufficiently large $R$. We retain the filled end. For the estimate near zero we use $h=\Im U$ on both halves of $\Omega$, so $h(\bar z)=-h(z)$.

\result{Lemma}{3.3}{} For sufficiently small fixed $\epsilon>0$ there are constants $C,C_0>0$ independent of $R$ such that
\begin{equation}\label{eq:5}
\sup_{|z|\le1/2}|h(z)|\le C/r,\qquad
\sup_{S_\epsilon}|\Im\psi|\le C/r.
\end{equation}
The image of the interior of $S_\epsilon$ in the coordinate $t=e^{2\pi i V}$ contains $|t|<\rho=e^{-2\pi C_0/r}$. On $S_\epsilon$ where $|t|\le\rho e^{-2\pi/r}$,
\begin{equation}\label{eq:6}
\psi=\psi(p)+O((\log r)/r).
\end{equation}

\proofstart{Proof} Put $M_0=\max_{|z|\le1/2}|h|$. Since $h(0)=0$, the interior harmonic gradient estimate on $|z|\le1/4$ gives $|h(z)|\le C_1 M_0|z|$ there with a numerical constant. Choose $\epsilon<1/4$ with $C_1\epsilon\le1/2$. On the remaining real boundary $|z-p|\ge\theta/R$, and on the cut semicircle $|z-p|\ge1-\epsilon$. Thus \eqref{eq:4} gives $|\nu|\le C_\epsilon/r$ on both parts. The upper logarithmic limits exist there by Lemma~\ref{res:3.2}. The increments cancel at the identified endpoints $-c_{\theta}\sim1$, and $\psi$ is regular at the filled end. On the real portion $h=0$, and on the cut $|h|\le M_0/2$. The maximum principle for both signs of $\Im\psi$ gives
\[
\sup_{S_\epsilon}|\Im\psi|\le M_0/2+C_\epsilon/r.
\]
On the upper half of $|z|=1/2$ we also have $|\nu|\le C_\epsilon/r$ by \eqref{eq:4}, enlarging the constant if needed. Since $h=\Im\psi+\nu$ there, reflection and the maximum principle on the full disk yield $M_0\le M_0/2+2C_\epsilon/r$. This proves \eqref{eq:5}.

Choose $C_0>\sup_{\partial S_\epsilon} r\nu$ uniformly, using the preceding boundary bound. On the boundary $|t|>\rho$, and $t$ has only one zero, simple, at the end. For $|\zeta|<\rho$, the argument principle applied to $t-\sigma\zeta$ for $0\le\sigma\le1$ gives exactly one preimage of $\zeta$ counting multiplicity. Equivalently one can use an interior contour close to the boundary, where the strict modulus inequality persists. Thus $\Psi=\psi\circ t^{-1}$ is holomorphic on this disk and $\Psi(0)=\psi(p)$. By \eqref{eq:5}, the harmonic gradient estimate for $\Im\Psi$ and the Cauchy--Riemann equations give $|\Psi'(t)|\le C'/(r(\rho-|t|))$. Radial integration gives
\[
|\Psi(t)-\Psi(0)|\le\frac{C'}r\log\frac{\rho}{\rho-|t|}
\le\frac{C'}r\log\frac1{1-e^{-2\pi/r}}=O((\log r)/r)
\]
in the stated range. \proofend

\subsection{Transfer across the seam}

We use a rectangle in the logarithm of the linearizing coordinate. Its width stays fixed as $R$ grows, even when the physical distance to $p$ is of order $1/R$.

\result{Lemma}{3.4}{ (coordinates across the seam)} Let $Z$ be the local inverse of $K$ with $Z(0)=p$. For a sufficiently small fixed $d_0>0$, $100/R\le d\le d_0$, and fixed $A>2$, consider
\[
\xi=u+i\phi,\qquad |u-\log d|<1/10,\qquad -1/10<\phi<A+1.
\]
There is a holomorphic function $\widetilde U$ on this rectangle with $\widetilde U(\log d)=U(Z(d))$. Its pieces have the form
\[
z_j=Z(e^{\xi-j\mu}),\qquad \widetilde U(\xi)=U(z_j)+j,\qquad j=0,1,\ldots .
\]
Only the first piece can meet the real axis. At points with $\Im z_j>0$ we have $V(z_j)+j=\xi/\mu$, and $\Im\widetilde U>0$ throughout $1/5<\phi<A+1$.

\proofstart{Proof} \emph{The two sides.} By Lemma~\ref{res:3.2} we can choose a fixed disk on which $|K'-1|<1/2$. Integration along segments gives injectivity, and Rouché's theorem on its boundary gives an inverse on a smaller fixed disk with
\[
Z(k)=p+k+O(k^2),\qquad Z'(k)=1+O(|k|).
\]
At radius $a=|k|$ the downward vertical line from $p$ has angle $\beta(a)=-\pi/2+O(a)$, since $|K(p-i y)|$ has derivative $1+O(y)$ for $y>0$ small. We extend the line locally below the real axis to define $\beta$ if necessary. The upper circular edge has angle
\[
\gamma(a)=\theta+\beta(a/R).
\]
Indeed the chord point at radius $a/R$ is at distance $(a/R)(1+O(a/R))<\theta/R$ from $p$, so it is on the actual upper chord. Its image under $F$ is on the upper arc near $p$ and multiplication by $Rp$ takes its $K$-coordinate to that of the arc point. This fixes the angle near $\pi/2$. Explicitly, for $z=e^{i\alpha}$ on this arc, $\arg(z-p)=(\alpha+\theta)/2-\pi/2$ and the lift of $\arg E(z)$ in Lemma~\ref{res:3.2} equals $(\theta-\alpha)/2$. Their sum is $\theta-\pi/2$, as required by the chord argument $-\pi/2$ and the increment $\mu$ of the logarithm.

\emph{The first piece.} Write $a_j=e^u/R^j$ and $\omega_j=\phi-j\theta$. Use $j=0$ up to $\omega_0=\gamma(a_0)$. To verify the region, the two signed functions
\[
\kappa_a(\omega)=\frac{\Re Z(ae^{i\omega})+c_{\theta}}{a},\qquad
\varrho_a(\omega)=\frac{|Z(ae^{i\omega})|^2-1}{2a}
\]
are $\cos\omega+O(a)$ and $\cos(\omega-\theta)+O(a)$ in $C^1$, respectively. We require $\kappa_a>0$ and $\varrho_a<0$ in the interior. On $[-1/10,2\pi/3]$, $\varrho_a$ has a single zero at $\gamma(a)$, since it is uniformly $C^1$-close to $-\cos\omega$ for small $a$ and large $R$, and this comparison function has just one simple zero there. At that zero $\kappa_a>0$ because the upper arc to the right of the chord has real part greater than $-c_{\theta}$. On $[\pi/4,2\pi/3]$ the function $\kappa_a$ decreases strictly, and before $\pi/4$ in the indicated interval it is positive. This gives both signs up to the transition. The real axis may be crossed freely since $U$ is holomorphic throughout $\Omega$. We only use $V$ on the upper side.

\emph{Subsequent pieces.} For $j\ge1$ use $\beta(a_j)\le\omega_j\le\gamma(a_j)$. The distance to $p$ is at most $2e^u/R<\theta/R$, so these pieces lie above the real axis. To check the signs on this sector, both are correct on $[-\pi/4,\pi/4]$. On $[-2\pi/3,-\pi/4]$, $\kappa_a$ increases and $\varrho_a$ decreases. At $\beta(a)$ the first vanishes and the second is negative because the chord point is inside the circle. On $[\pi/4,2\pi/3]$ the signs follow as for the first piece. This also excludes additional crossings.

\emph{Gluing and branches.} The transition occurs at
\[
\phi=j\theta+\gamma(a_j)=(j+1)\theta+\beta(a_{j+1}).
\]
\Needspace{8\baselineskip}
For clarity, the ranges in each local coordinate are as follows, restricted to the rectangle above.

\begin{center}\small\renewcommand{\arraystretch}{1.2}\begin{tabularx}{\linewidth}{@{}ll l >{\raggedright\arraybackslash}X@{}}\toprule
Piece & Radius in the $K$-plane & Local angle & Half-plane of $z_j$ \\
\midrule
$j=0$ & $e^u$ & $-1/10<\phi\le\gamma(a_0)$ & Either, including the real axis \\
$j\ge1$ & $e^u/R^j$ & $\beta(a_j)\le\phi-j\theta\le\gamma(a_j)$ & Strictly upper \\
\bottomrule\end{tabularx}\end{center}

The angles of successive transitions differ by $\theta+O(a_{j+1})$, bounded away from zero. Thus only a bounded number of pieces occur for fixed $A$. At each transition $z_{j+1}=g(z_j)$, and the identity extends locally by linearization. The seam identity $U(z_j)=U(z_{j+1})+1$ therefore matches the holomorphic germs of $\widetilde U$. For every upper representative, the imaginary part of $\operatorname{Log}(z_j-p)+J(z_j)$ lies in $[-\pi/2-O(d_0),\pi/2+O(d_0)]$. It equals $\omega_j$ modulo $2\pi$ and both lie in $(-\pi,\pi)$, so equality holds without a turn. This proves $V(z_j)+j=\xi/\mu$. Finally, for $1/5<\phi\le\gamma(a_0)$ the expansion of $Z$ gives $\Im z_0=\theta/R+a_0\sin\phi+O(a_0^2)>0$. Positivity in later pieces follows from their distance to $p$. \proofend

\result{Lemma}{3.5}{ (transfer to the real axis)} Uniformly for $100/R\le d\le d_0$,
\begin{equation}\label{eq:7}
U(-c_{\theta}+d)=\Re\psi(p)+\frac{\log d}{r}+O((\log r)/r).
\end{equation}

\proofstart{Proof} Take $A>\max(C_0,C)+3$ fixed, with $C_0,C$ as in Lemma~\ref{res:3.3}. On the rectangle of \mbox{Lemma~\ref{res:3.4}} we have $|\Im\widetilde U|\le C_A/r$. Indeed \mbox{$|z_j|\ge1-2e^{1/10}d_0>\epsilon$} for each upper representative, so \eqref{eq:5} applies, and
\[
\Im\widetilde U=\Im\psi(z_j)+\frac{r\phi-\theta u}{r^2+\theta^2},
\qquad |u|\le r+O(1).
\]
Any lower representative occurs in the first piece with $-1/10<\phi\le1/5$. Its reflection has horizontal displacement at least $d/2$ to the right of $p$ by the expansion of $Z$. Thus \eqref{eq:4}--\eqref{eq:5} and reflection give the same bound, since $d/2\ge50/R$. Continuity covers the real points.

The segment $\log d+i[0,A]$ stays at least $1/10$ from the rectangle boundary. The gradient estimate for $\Im\widetilde U$ and the Cauchy--Riemann equations give
\[
\widetilde U(\log d+iA)=U(Z(d))+O_A(1/r).
\]
The disk centered at $-c_{\theta}+d$ of radius $d/2$ lies in $\Omega$ since $c_{\theta}-d+d/2<1$. It contains $Z(d)$ within radius $d/4$ since $\theta/R\le\pi d/100$ and $Z(d)-p=d+O(d^2)$. On this disk $|h|=O(1/r)$ by the same horizontal displacement estimate and reflection. Hence $|U'|=O(1/(rd))$ on the concentric disk of radius $d/4$, giving $U(Z(d))=U(-c_{\theta}+d)+O(1/r)$.

At $\xi=\log d+iA$ the upper representative satisfies
\[
\nu=\frac{rA-\theta\log d}{r^2+\theta^2}\ge\frac{\max(C_0,C)+1}{r},\qquad
\Re(\xi/\mu)=\frac{\log d}{r}+O_A(r^{-2})
\]
for all sufficiently large $R$. Thus $h\ge1/r$ there by \eqref{eq:5}, and $|t|\le\rho e^{-2\pi/r}$ at this point of $S_\epsilon$. Applying \eqref{eq:6} to $\widetilde U-\xi/\mu=\psi(z_j)$ and taking real parts proves \eqref{eq:7}. \proofend

\proofstart{Proof of Theorem~\ref{res:3.1}} On the real segment from $-c_{\theta}+d_0$ to $1-c_{\theta}$, \eqref{eq:4}--\eqref{eq:5} and reflection give $|h|=O(1/r)$ in a fixed neighborhood, using the first bound of \eqref{eq:5} near zero. Hence $U'=O(1/r)$ there. Since $U(0)=0$, \eqref{eq:7} at $d_0$ gives $\Re\psi(p)=O((\log r)/r)$. This proves \eqref{eq:3} for $d=R^{-y}\in[100/R,1]$. At the other endpoint $U(-c_{\theta})=U(1)-1>-1$. Monotonicity and \eqref{eq:7} at $100/R$ squeeze the remaining values between $-1$ and $-1+O((\log r)/r)$, as required.

For the derivative lower bound take $d=d_0$ in Lemma~\ref{res:3.5}. At the top point $h\ge1/r$ by the choice of $A$. By Lemma~\ref{res:3.4}, $\Im\widetilde U$ is positive on the subrectangle $1/5<\phi<A+1$. Harnack's inequality along the center line from $A$ to $1/2$ gives $h(Z(d_0 e^{i/2}))\gtrsim 1/r$, with constants independent of $R$. This last point stays in a compact subset of the upper unit half-disk by the expansion for $Z$. A fixed finite chain of interior disks in that half-disk, contained in $\Omega$ for large $R$, gives $h(i/4)\gtrsim1/r$. The Poisson formula on $|z|<1/2$ and odd reflection give
\[
B_w=\partial_y h(0)=\frac4\pi\int_0^\pi h(e^{i\alpha}/2)\sin\alpha\,d\alpha .
\]
The integral over $[\pi/3,2\pi/3]$ alone gives the lower bound by Harnack's inequality. The upper bound follows from \eqref{eq:5}. \proofend

\result{Corollary}{3.6}{} The derivative in height satisfies
\[
T_w'(1)\asymp w\lambda\log\lambda\,\log\log\lambda .
\]

\proofstart{Proof} Differentiating $A_w(w^x)=A_w(x)+1$ at $0$ and $1$ gives $A_w'(w)=A_w'(0)/(w\lambda^2)$. Now $Q A_w'(0)=B_w$ and $Q=R/\lambda$, so $T_w'(1)=w\lambda R/B_w$. Apply \eqref{eq:3}. \proofend

This determines the order within the earlier bounds $w\lambda\log\lambda\lesssim T_w'(1)\lesssim w\lambda(\log\lambda)^3$ of \mbox{\cite[Theorem~E]{KatoAbel}}.

Seo \cite[Lemma~7.1]{SeoRanks} bounds the reciprocal of the Abel derivative at zero in the rank-four step of a construction of hyperoperations. Writing Seo's $B$ as $\lambda$, we can compare these bounds with our estimate.
\[
\frac{\log\lambda}{8\lambda}\le\frac{1}{A_w'(0)}\le\frac{\lambda}{2},
\qquad
\frac{1}{A_w'(0)}=\frac{Q}{B_w}\asymp
\frac{\log\lambda\,\log\log\lambda}{\lambda}.
\]
The order follows directly from Theorem~\ref{res:3.1} and $R\sim\log\lambda$.

To justify the comparison, let $\mathcal A$ be Seo's Abel function with $\mathcal A(1)=0$. By \cite[Sections~3 and~7]{SeoRanks}, its upper slit runs left from $Qp$, and $\Im\mathcal A>0$ above the real axis in its domain. Thus $E_{\mathcal A}(z)=\exp(2\pi i\mathcal A(Qz))$ is defined on the upper initial region and across its open sides. The Abel identity continues from the real endpoint along the chord, since both the chord and its image avoid the slit up to the excluded fixed point. Hence $E_{\mathcal A}$ descends to the disk $S$ of Section~\ref{sec:3.1} and extends at the filled end by boundedness. It has modulus one on the real boundary and winds once around zero there, since $\mathcal A$ increases by one between the identified endpoints. By the argument principle its only zero is simple and must be at the filled end. The quotient by $e^{2\pi iU}$ and its reciprocal therefore have modulus at most one by the maximum principle. The quotient is constant and equals one at $z=0$. Since $\mathcal A(0)=A_w(0)=-1$, the two Abel functions agree near zero.

\section{Fractional heights and separation}\label{sec:4}

\result{Theorem}{4.1}{} Write $G=\log^{\circ3}$. Uniformly on each compact subinterval of $0<s<1$,
\begin{equation}\label{eq:8}
G(T_w(s))=sG(w)+O(\log r).
\end{equation}
Here $O(\log r)=O(\log^{\circ4}w)$. In particular
\[
T_w(s)=\exp\!\left(\exp\!\left((\log\log w)^{s+o(1)}\right)\right)\!.
\]

\proofstart{Proof} For $x=-c_{\theta}+R^{\sigma-1}$, $0\le\sigma\le1$, the first exponential iterate is $w^{Qx}=Qe^{R^\sigma}$. Thus $A_w(w^{Qx})=U(x)$ and
\[
A_w\!\left(\exp(R e^{R^\sigma})\right)=1+U(x)
=\sigma+O((\log r)/r).
\]
For $s$ in the stated interval take $\sigma_\pm=s\pm C(\log r)/r$ with $C$ larger than the uniform error constant. Eventually both lie in $(0,1)$ and monotonicity brackets $T_w(s)$ by the corresponding arguments. Their triple logarithms are $\log(r+R^{\sigma_\pm})=\sigma_\pm r+o(1)$ uniformly. Since $G(w)=\log(r+c_{\theta}R)=r+o(1)$, this proves \eqref{eq:8}. \proofend

For each fixed $0<s<1$ and all $\alpha,\beta>0$ we consequently have
\[
(\log w)^\beta=o(T_w(s)),\qquad
T_w(s)=o\!\left(\exp((\log w)^\alpha)\right)\!.
\]
Indeed $\log\log T_w(s)=(\log\log w)^{s+o(1)}$ grows faster than $\log\log\log w$ and slower than $\log\log w$. Thus $T_w(s)$ grows faster than every positive power of $\log w$ and slower than every $\exp((\log w)^\alpha)$ with $\alpha>0$.

\proofstart{Proof of Theorem~\ref{res:1.2}} First, if $c\ge2$, then $T_c(t)>t$ for $0<t\le1$ and for $1<t\le2$, by strict increase from $T_c(0)=1$ and $T_c(1)=c$. Also $T_c(2)=c^c\ge4$, and $T_c(n)>n+1$ implies $T_c(n+1)>2^{n+1}>n+2$ for integers $n\ge2$. Monotonicity on each $[n,n+1]$ proves the hypothesis.

Now let $c>\eta$ satisfy the stated hypothesis, and put $L=T_c$ on the positive ray. For every $0<u<v$, the iterates $u_n,v_n$ of Theorem~\ref{res:2.2} increase to infinity since a finite limit would be a fixed point. Moreover
\[
L'(t+1)=(\log c)L(t+1)L'(t).
\]
Choose $t_0$ so that the multiplier is at least two for all $t\ge t_0$. The derivative has a positive minimum on $[t_0,t_0+1]$ by \cite[Section~7.2]{KatoAbel} and inversion. Writing $t=t_0+j+\sigma$ with integer $j\ge0$ and $0\le\sigma<1$, we obtain
\[
L'(t)\ge 2^j\min_{t_0\le \xi\le t_0+1}L'(\xi)\longrightarrow\infty .
\]
Hence $v_{n+1}-u_{n+1}\ge2(v_n-u_n)$ eventually by the mean value theorem, and $v_n-u_n\to\infty$.

Fix $0<s<1$. For $H=\log G=\log^{\circ4}$ on a sufficiently large ray, \eqref{eq:8} gives
\[
H(w)-H(F_s(w))\longrightarrow-\log s>0.
\]
This gives \eqref{eq:1} with $\ell=1$. Write $\operatorname{lg}_c(x)=\log_c x$. Inductively $\log^{\circ j}x=(\log c)\operatorname{lg}_c^{\circ j}(x)+O_c(1)$ for $1\le j\le4$. The first identity is exact. At each subsequent step the logarithm adds $\log(\log c)+o(1)$ to $\log(\operatorname{lg}_c^{\circ j}(x))$, since $\operatorname{lg}_c^{\circ j}(x)\to\infty$ and $\log c>0$. As $L(t+1)=c^{L(t)}$,
\[
H(L(t))=(\log c)L(t-4)+O_c(1).
\]
Eventually $v_n-4\ge u_n-3$, so with $z=L(u_n-4)\to\infty$,
\[
\frac{L(v_n-4)}{L(u_n-4)}\ge\frac{c^z}{z}\longrightarrow\infty .
\]
This proves \eqref{eq:2}. Theorem~\ref{res:2.2} gives the required chain. Only divergence of the chosen pair of orbits was used after the first step, so the same argument works for any such pair even if $L$ has fixed points elsewhere. If $s\ge1$, Proposition~\ref{res:1.1} excludes separation. The rational set $\{2,1/2\}$ works, and no singleton does. \proofend

The condition on $c$ is equivalent to absence of a positive fixed point of $T_c$, by continuity and $T_c(0)=1$. We now distinguish the prescribed order of the two operations from arbitrary use of the two parameters.

\section{Bases with a positive fixed point}\label{sec:5}

This case occurs already for $c=3/2>\eta$. Indeed $T_c(1)=3/2>1$ and $T_c(2)=(3/2)^{3/2}<2$, so there is a fixed point in $(1,2)$.

For every $c>\eta$ we have $L_c(t)>t$ eventually. To see this, put $z_n=T_c(n)$. The inequality $\log x/x\le 1/e<\log c$ for $x>0$ gives $z_{n+1}=c^{z_n}>z_n$ and excludes a finite limit. Thus $z_{n+1}/z_n\to\infty$, so $z_n>n+1$ eventually. Monotonicity fills the intervals between integers. Since $T_c(0)=1$, the positive fixed points, when present, form a compact set. Denote the least and greatest by $p_0$ and $p_1$, allowing equality. Every such point $p$ satisfies $p=T_c(p)>1$, hence $p>T_c(1)=c$.

\result{Proposition}{5.1}{ (prescribed order)} For $c>\eta$ and $s>0$, the family of chains $F_s^{\circ k}\circ L_c^{\circ n}$ with $k,n\ge1$ separates all pairs if and only if $0<s<1$ and $T_c$ has no positive fixed point.

\proofstart{Proof} Theorem~\ref{res:1.2} and Proposition~\ref{res:1.1} leave only the case $0<s<1$ with a positive fixed point. On $(0,p_0)$ we have $t<L_c(t)<p_0$. Thus every interval $(p_0-\epsilon,p_0)$ with $0<\epsilon<p_0$ is forward invariant under $L_c$.

We show that all points in one such interval admit the same number of successive $F_s$ steps. Start at $p_0$ and let $j$ be the first index for which $F_s^{\circ j}(p_0)\le\eta$. This index exists by Lemma~\ref{res:2.1} applied with $M>p_0$. Here $j\ge1$. All earlier values are strictly above $\eta$ and remain so on a common neighborhood by continuity. Hence on a neighborhood of $p_0$ the first $j$ steps are defined and their composition $W$ is real analytic by \cite[Theorem~D]{KatoAbel}. If $W(p_0)<\eta$, all nearby points admit exactly $j$ steps. If $W(p_0)=\eta$, real analyticity makes $W-\eta$ either identically zero or of constant strict sign on a sufficiently small left interval. In the nonpositive case precisely $j$ steps are possible. In the positive case, shrink the interval until $W$ takes values so close to $\eta$ from above that $F_s(W(t))<\eta$, by Lemma~\ref{res:2.1}. Then precisely $j+1$ steps are possible.

On the resulting invariant interval let $N_0$ be the common number of possible steps. Every $L_c^{\circ n}$ preserves the interval, so $F_s^{\circ k}\circ L_c^{\circ n}$ is defined there exactly when $k\le N_0$. No two distinct points of that interval can be separated in this order. \proofend

\result{Proposition}{5.2}{ (separation above the greatest fixed point and a sufficient condition)} Suppose $c>\eta$, $0<s<1$, and $T_c$ has a positive fixed point.

\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item Every pair $0<u<v$ with $v>p_1$ can be separated by a chain $F_s^{\circ k}\circ L_c^{\circ n}$ with $k,n\ge1$.
\item If $F_c:w\mapsto T_w(c)$ is strictly increasing on $[c,p_1]$, then $\{c,s\}$ separates all pairs. In particular, strict increase on $\mathcal B$ suffices.
\end{enumerate}

\proofstart{Proof} By maximality of $p_1$, continuity and the eventual inequality proved above, $L_c(t)>t$ on $(p_1,\infty)$. Every orbit starting there diverges. For $p_1<u<v$, the derivative and logarithm estimates in the proof of Theorem~\ref{res:1.2} give \eqref{eq:2} for these two orbits, so Theorem~\ref{res:2.2} applies. For $u\le p_1<v$, we have $1<L_c^{\circ n}(u)\le p_1$ for every $n\ge1$, while $L_c^{\circ n}(v)\to\infty$. Choose $N$ from Lemma~\ref{res:2.1} with $M=p_1$. Then $F_s^{\circ N}$ fails on the first image and succeeds on the second for all sufficiently large $n$.

For the second assertion take $0<u<v\le p_1$. Their images under $L_c^{\circ2}$ are ordered and belong to $(c,p_1]$. For $w>\eta$ we have $F_c(w)>T_w(1)=w$. Write $x_i,y_i$ for the two values after $i$ applications of $F_c$ to these images. Let $\ell$ be the first index with $y_\ell>p_1$. It is finite because $F_c(w)-w$ has a positive minimum on $[c,p_1]$. For $0\le i<\ell$, the induction hypothesis $c<x_i<y_i\le p_1$ implies $c<x_{i+1}<y_{i+1}$ by strict increase on that interval and $F_c(x_i)>x_i$. This covers the crossing step even when $y_{\ell-1}=p_1$ or both outputs exceed $p_1$. No monotonicity above $p_1$ is required. Part 1 now gives a separating chain of the form
\[
F_s^{\circ k}\circ L_c^{\circ n}\circ F_c^{\circ\ell}\circ L_c^{\circ2}. \tag*{$\square$}
\]

\result{Remark}{5.3}{ (base derivative)} In the setting of Proposition~\ref{res:5.2}, it suffices that $T_w(c-1)$ be nondecreasing in $w$ on $[c,p_1]$. Indeed $T_w(c)=w^{T_w(c-1)}$ and the exponent is positive. Following the parameter choice of Justus \cite[Sections~1 and 6]{Justus}, write $\tau=\log\log w$ and $\dot A_w(x)=\partial_\tau A_w(x)$ at fixed $x$. Differentiating $A_w(T_w(t))=t$ at fixed height by \cite[Theorem~D]{KatoAbel} gives
\[
\partial_\tau T_w(t)=-\frac{\dot A_w(T_w(t))}{A_w'(T_w(t))}.
\]
Since $A_w'>0$ and $d\tau/dw>0$, the sign $\dot A_w(T_w(c-1))\le0$ on $[c,p_1]$ suffices.

For $D_w(t)=\dot A_w(T_w(t))$ one has
\begin{equation}\label{eq:9}
D_w(0)=0,\qquad D_w(t+1)=D_w(t)-\frac{T_w(t)}{T_w'(t)}\quad(t>-2).
\end{equation}
Indeed $A_w(1)=0$. Differentiating $A_w(w^x)=A_w(x)+1$ in $\tau$ at fixed $x$ gives $\dot A_w(w^x)+A_w'(w^x)w^x x\log w=\dot A_w(x)$. Use $A_w'(w^x)w^x\log w=A_w'(x)$ and then put $x=T_w(t)$. The subtracted term is positive for $t\ge0$. Thus $D_w(n)<0$ at every positive integer, and a nonpositive sign on $0<t<1$ would imply a nonpositive sign for all positive heights at that base. For Proposition~\ref{res:5.2} only the height $c-1\in(0,1)$ is needed, since a positive fixed point forces $c<2$.

Justus \cite[Theorem~13]{Justus} constructs a solution of a selection problem under (K1)--(K2) and identifies it with the base derivative under the additional assumption (K3). Our identities use \cite{KatoAbel} and the Abel equation directly. We have not deduced the required sign from the selection principle.

\subsection{A bound in terms of the fixed points}

Fix $c>\eta$ and $0<s<1$. Write $x\sim y$ when every chain over $\{c,s\}$ has the same definedness on $x$ and $y$. If $x\sim y$ and a chain $W$ is defined at both points, then $W(x)\sim W(y)$, since a separating continuation would separate the original inputs. This applies in particular to every iterate of $L_c$.

\result{Proposition}{5.4}{ (size and structure of the classes)} Let $m$ be the number of positive fixed points of $T_c$. It is finite. If $m=0$, every class is a singleton. If $m\ge1$, list the fixed points as $e_1<\cdots<e_m$, where $e_1=p_0$ and $e_m=p_1$. Every nonsingleton class lies in $(0,p_1]$ and satisfies one of the following alternatives.

\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item It consists entirely of fixed points.
\item It contains no fixed point and meets each interval $I_i=(e_{i-1},e_i)$, $1\le i\le m$, in at most one point, where $e_0=0$.
\end{enumerate}

Consequently every class has at most $\max\{1,m\}$ elements, uniformly in $s$. In particular $\{c,s\}$ separates all pairs when $m\le1$.

\proofstart{Proof} The positive fixed points form a compact set when nonempty, as shown at the start of Section~\ref{sec:5}. They are isolated because $L_c(t)-t$ is real analytic and nonzero at zero. Thus $m$ is finite. Theorem~\ref{res:1.2} handles $m=0$. Assume $m\ge1$. Proposition~\ref{res:5.2}(1) excludes every point above $p_1$ from a nonsingleton class.

\emph{One common initial chain.} Set
\[
\delta_c=\min_{c\le w\le p_1}(F_c(w)-w)>0,\qquad
b_*=\left\lfloor\frac{p_1-c}{\delta_c}\right\rfloor+1,\qquad
Q_*=F_c^{\circ b_*}\circ L_c^{\circ2}.
\]
The first two steps map $(0,p_1]$ into $(c,p_1]$. While a value stays in $[c,p_1]$, each application of $F_c$ gains at least $\delta_c$. Since $c+b_*\delta_c>p_1$, the orbit crosses $p_1$ by step $b_*$ and stays above it by $F_c(w)>w$. This uses no comparison of different orbits. Distinct outputs above $p_1$ are separable by Proposition~\ref{res:5.2}(1). Therefore
\begin{equation}\label{eq:10}
x\sim y,\quad 0<x,y\le p_1
\quad\Longrightarrow\quad
Q_*(L_c^{\circ n}(x))=Q_*(L_c^{\circ n}(y))\quad(n\ge0).
\end{equation}
Here $L_c$ preserves $(0,p_1]$ and its zeroth iterate is the identity.

By \cite[Theorem~D]{KatoAbel}, $Q_*$ is real analytic on an open interval containing $[0,\infty)$, since $L_c^{\circ2}(0)=c>\eta$ and every further intermediate input is admissible. It is nonconstant because $Q_*(t)>L_c^{\circ2}(t)\to\infty$. Thus each fiber on $[0,p_1]$ is finite by isolation of zeros and compactness. Moreover, on each side of any $e_i$ the map $Q_*$ is strictly monotone sufficiently close to $e_i$, since its derivative has no zeros in a sufficiently small punctured neighborhood. The two directions of monotonicity need not agree.

\emph{Iteration within the intervals.} Strict increase of $L_c$ and the fixed endpoints give $L_c(I_i)\subset I_i$, also for $i=1$ since $L_c(t)>0$ there. On $I_i$ the sign of $L_c(t)-t$ is constant and nonzero. Every orbit in $I_i$ is strictly monotone and bounded, so it converges to the endpoint selected by this sign. The limit is a fixed point by continuity. On $I_1$ the sign is positive.

If a nonfixed point in $(0,p_1]$ were equivalent to a fixed point, \eqref{eq:10} would put its infinitely many distinct iterates in a single finite fiber. If two distinct points of the same $I_i$ were equivalent, their iterates would remain distinct and tend to the same endpoint from the same side. The one-sided injectivity of $Q_*$ there contradicts \eqref{eq:10}. This proves the alternatives and the bound. \proofend

\subsection{A sufficient condition using first exits}

For $m\ge1$ consider the fixed points of $L_c$ as inputs to the different map $F_c$. Define
\[
n_i=\min\{n\ge1:F_c^{\circ n}(e_i)>p_1\},\qquad
Y_i=F_c^{\circ n_i}(e_i).
\]
Each $n_i$ is finite and at most $b_*$ by the increment bound above. Say that $e_i$ attracts from both sides if the two adjacent open intervals have orbits converging to $e_i$ under $L_c$. This requires $i<m$, since the orbits above $p_1$ diverge.

\result{Proposition}{5.5}{ (first-exit criterion)} Suppose that

\begin{enumerate}\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}
\item the pairs $(n_i,Y_i)$ are pairwise distinct, and
\item for every $e_i$ attracting from both sides,
\[
(F_c^{\circ n_i})'(e_i)\ne0.
\]
\end{enumerate}

Then $\{c,s\}$ separates all pairs for every $0<s<1$.

\proofstart{Proof} Suppose $x\sim y$ with $x\ne y$. By Proposition~\ref{res:5.4} both belong to $(0,p_1]$. The orbits $x_j=L_c^{\circ j}(x)$ and $\widetilde y_j=L_c^{\circ j}(y)$ remain distinct and equivalent, and converge to fixed points, say $e_i$ and $e_k$. For every fixed $h\ge1$, the two orbits eventually lie in $\mathcal B$ because their limits exceed $c>\eta$. Since $F_c(w)>w$ there, $F_c^{\circ h}$ can be applied to both. Its images are equivalent and converge respectively to $F_c^{\circ h}(e_i)$ and $F_c^{\circ h}(e_k)$.

If $i\ne k$, choose $h=\min(n_i,n_k)$. For unequal exit times one limiting image exceeds $p_1$ and the other is at most $p_1$. For equal times the images exceed $p_1$ and are distinct by condition~1. In either case, for large $j$ the two images are distinct with at least one above $p_1$, even if the other limiting image equals $p_1$. This contradicts Proposition~\ref{res:5.2}(1).

If $i=k$ and one point were fixed, Proposition~\ref{res:5.4} would make both fixed. Their common limit would then force $x=y$. Thus neither is fixed. They belong to different intervals converging to $e_i$, hence approach it from opposite sides. Condition~2 gives local injectivity of $F_c^{\circ n_i}$ at $e_i$. Both images of the iterates are therefore distinct for large $j$ and converge to $Y_i>p_1$. This again contradicts Proposition~\ref{res:5.2}(1). \proofend

Once the full fixed-point list and the attracting sides are known, the criterion compares exit values only for equal exit times. Its derivative test uses just the factors
\[
(F_c^{\circ n_i})'(e_i)=\prod_{j=0}^{n_i-1}F_c'(F_c^{\circ j}(e_i)),
\]
whose arguments all belong to $[c,p_1]$. No behavior after the first exit is needed. A common iterate sending all the fixed points above $p_1$ with distinct images and nonzero derivatives at the two-sided attracting points also suffices. Indeed equal first-exit data would give equal images at that common time, and a zero derivative at first exit would persist by the chain rule.

These are sufficient conditions. Their failure would not by itself produce an indistinguishable pair. It remains open here whether every class is a singleton for every $c>\eta$ and $0<s<1$ when $m\ge2$.

\section*{AI use}

OpenAI ChatGPT (GPT-6.3 Astra), including the use of Codex, was used for the initial research, development and verification of the descent argument, derivation of estimates, literature searches, and drafting of the manuscript. Anthropic Claude Opus 5.6 provided AI review of successive drafts, proposed the fractional-height asymptotic and the derivative estimate, outlined a proof using the linearizing coordinate, and proposed the fourth-logarithm argument for separation. It also proposed the fixed-point count bound and a sufficient condition using a common iterate of the fixed points. Further suggestions included the critical-base limit and its application to all fractional heights, amplification by fixed-base iteration for bases at least two, a global monotonicity criterion, the separation argument above the greatest fixed point, and the derivative recurrence in Remark~\ref{res:5.3}. ChatGPT (GPT-6.3 Astra) with Codex developed the maximum-principle and seam-crossing arguments in Section~\ref{sec:3}, supplied the proof of the critical-base estimate by comparing orbit increments and derivatives, derived the two-sided bound using distortion and secant slopes, verified the fixed-base extension, proved the obstruction for the prescribed order, localized the monotonicity hypothesis, established a uniform finite bound via analytic fibers, verified the refinement in Proposition~\ref{res:5.4}, derived the first-exit criterion in Proposition~\ref{res:5.5}, compared the base-derivative formulation with \cite{Justus}, rechecked Propositions~\ref{res:5.4} and~\ref{res:5.5}, compared the Abel coordinates in \cite{SeoRanks} and Section~\ref{sec:3}, revised the manuscript, and prepared and checked the LaTeX source and PDF.

\end{document}